\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype}
\usepackage[textwidth=154mm,textheight=243mm,centering,headheight=14pt]{geometry}
\usepackage{booktabs,array,tabularx,enumitem,graphicx,tikz,needspace}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{183F66}
\definecolor{sea}{HTML}{076A63}
\definecolor{oxide}{HTML}{A83A14}
\definecolor{wash}{HTML}{E8F2F1}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{question}[theorem]{Question}
\newcommand{\guide}[1]{\medskip\par\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
#1\bottomrule\end{tabularx}\end{minipage}\par\medskip}
\setlist{leftmargin=1.7em}
\microtypesetup{expansion=false}
\hypersetup{pdftitle={Strong monodromy with multiplicities for every plane ideal}}
\title[Strong monodromy for plane ideals]{Strong monodromy with multiplicities for every plane ideal}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
Let $I$ be a nonzero proper ideal germ on a smooth complex surface. Every pole of its local topological zeta function is a root of the Bernstein--Sato polynomial of $I$ with at least the order of the pole. The conclusion extends to subscheme germs of embedding dimension at most two in any smooth ambient space and to sums of their ideals in independent variables. A product formula for exponential tails computes the topological poles of the sum, including cancellations. The same multiplicity bound holds for the real parts of poles on compatible split models with good reduction. We use the surface pole criterion of Van Proeyen and Veys. At an exceptional component a residue on a punctured projective line detects the unit in the graph quotient. A primitive would give a vector field vanishing at three or more points. Equal-ratio crossings occur only at the log canonical threshold, where radial integration gives the multiplicity.
\end{abstract}
\maketitle
\tableofcontents
\guide{
Nonzero proper surface ideal & Every topological pole gives a Bernstein root with at least its pole order. & \hyperref[double]{\S7}\\
Exceptional component in the pole list & A nonzero twisted period kills all positive shifts. & \hyperref[map]{\S5}\\
Equal adjacent ratios & Their common value is the log canonical threshold. & \hyperref[tree]{\S7}\\
Compatible split good reduction & The order bound holds at every phase. & \hyperref[arith]{\S8}\\
Independent sums & The product of the tails gives the exact topological pole orders. & \hyperref[sums]{\S10}\\
Embedding dimension at most two & Independent coordinates translate both the roots and the poles, preserving orders. & \hyperref[ambient]{\S9}\\
}
\section{The surface theorem}
Principalization gives many candidate poles. We first identify which candidates can survive cancellation. We then work on the corresponding exceptional curves. The reason a curve detects a root is that the original generators can be moved while keeping their ideal unchanged.
Let \(I\subset\mathcal O_{X,x}\) be a nonzero proper ideal, where \(X\) is a smooth complex surface.
Let \(b_{I,x}(s)\) be the Budur--Musta\c{t}\u{a}--Saito Bernstein--Sato polynomial, with
the convention \(b_{(f),x}=b_{f,x}\).

\begin{theorem}\label{main} Every pole \(-\rho\) of order \(r\) of the local topological
zeta function of \(I\) satisfies
\begin{equation*}
(s+\rho)^r\mid b_{I,x}(s). \tag{1}
\end{equation*}
Here \(r\leq2\). Every pole of order two is the log-canonical-threshold pole.

The same conclusion applies to the standard related zeta functions whenever
their poles satisfy the necessary surface pole criterion quoted in
Section 2 and their pole order is bounded by the number of equal-ratio
components meeting. This includes the usual non-equivariant motivic and Hodge
versions and the arithmetic resolution formulas with compatible good
reduction. The arithmetic scope is stated explicitly in Section 8.
\end{theorem}

For the principal ideal of a plane curve, Blanco
\cite[Proposition C and Section 8]{Blanco} proves the multiplicity
assertion, including for nonreduced curves.
For a single polynomial, Esterov \cite{Est} treats poles of order at
least the dimension minus one. Tan \cite{Tan} treats the multivariable
Bernstein--Sato ideal of tuples of plane curves, allowing common factors.
We use his residue obstruction. Here the zeta integral records the
minimum of the orders of the generators, and the functional equation
for the single ideal polynomial permits negative individual shifts.
The proof in Section~5 checks the entire space of shifts of total
degree one. The multiplicity assertion requires a further argument
at the first pole.

We use the graph convention of \cite{BMS}. Choose any generating tuple \(g=(g_1,\ldots,g_m)\) of \(I\), and put
\[
B_g=\mathcal O_X[u_1,\ldots,u_m]\delta,\qquad
t_a=g_a-\partial_{u_a},\quad \partial_{t_a}=u_a,\quad
s_I=-\sum_a\partial_{t_a}t_a .
\]
Source differentiation acts by
\[
\partial_{x_j}(h u^\nu\delta)=
(\partial_{x_j}h)u^\nu\delta-
h\sum_a(\partial_{x_j}g_a)u^{\nu+e_a}\delta.
\]
Retain the unit lattices
\begin{equation*}
\begin{split}
\mathcal A_I&=\mathcal O_X[g_a u_b]
 =\bigoplus_{k\geq0}I^k\operatorname{Sym}^k(\mathcal O_X^m),\\
N&=\mathcal D_X\mathcal A_I\delta,\qquad
N^+=\mathcal D_X I\mathcal A_I\delta,\qquad Q_I=N/N^+ . 
\end{split} \tag{2}
\end{equation*}
Thus \(b_I\) is the monic generator of the scalar annihilator of \(Q_I\). These are the
whole lattices, including every normal degree.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\draw[ink,very thick] (0,0) ellipse (2.05 and .82);
\foreach \a/\b/\l in {-1.6/.51/1,0/.82/2,1.6/.51/3}{
\draw[sea,thick] (\a-.32,\b-.6)--(\a+.32,\b+.6);
\fill[oxide] (\a,\b) circle(2.5pt);
\node[above,oxide] at (\a-.19,\b+.15) {$p_{\l}$};}
\node at (0,-.4) {$E\simeq\mathbb P^1$};
\draw[->,thick,ink] (2.3,0)--(3.65,0) node[midway,above] {$\Phi/\Omega$};
\node[align=left,anchor=west] at (3.85,0) {$\nabla\Phi=\Omega\;\Longrightarrow\;v(p_i)=0$\\[6pt]
$\deg T_E=2\;<\;\#\{p_i\}$\\[6pt]\textcolor{oxide}{$v=0$ contradicts $\Omega\ne0$}};
\end{tikzpicture}
\caption{Three punctures suffice. At an old crossing or a transverse zero of a divided generator, the residue exponent is strictly negative. Equation (5) forces a zero of the putative vector field at each puncture.}
\end{figure}

\section{The surface pole criterion}

Let \(\pi:Y\to X\) be the minimal principalization of \(I\) near \(x\), with
\[
I\mathcal O_Y=\mathcal O_Y(-D),\quad
D=\sum_A N_A A,\quad
K_{Y/X}=\sum_A(\nu_A-1)A .
\]
Components of the common curve factor of \(I\) are included. At an exceptional
component \(E\), let \(k_E\) be the number of other components of \(D\) meeting
\(E\), and let \(d_E\) be the number of points where the strict transform of
a general member, after removal of the common curve factor, meets \(E\).
Equivalently \(d_E=-D\cdot E\). Put
\[
\rho_E=\nu_E/N_E,\qquad
\epsilon_A=\nu_A-\rho_E N_A\quad(A\ne E,\ A\cap E\ne\varnothing).
\]
Van Proeyen and Veys \cite[Lemma 4.3 and Theorem 4.4]{VV} give the bounds
\begin{equation*}
-1\leq\epsilon_A<1,\qquad
\sum_{A\cap E\ne\varnothing}\epsilon_A=k_E-2+\rho_Ed_E; \tag{3}
\end{equation*}
and every topological pole is supplied by one of:

\begin{enumerate}
\item a common strict-transform component, with \(\rho=1/N_A\);
\item an exceptional component with \(d_E>0\);
\item an exceptional component with \(k_E\geq3\).

\end{enumerate}
Their Remark 4.5 records the corresponding necessary pole condition for
motivic, Hodge, and arithmetic zeta functions, referring to Section 6 of
their earlier pole-classification paper. The residue proof below uses the
strict upper bound in (3), together with this exact list.

The statements extend from polynomial ideals to convergent ideal germs by
the same finite sequence of point blowups and the same local intersection
identities. The pole formula, the inequalities, and the argument are local
analytic statements on that sequence. Each divisor valuation and each
leading residue uses only finitely many jets of the original convergent
generators and coordinate changes. On the exceptional
\(\mathbb P^1\), the leading coefficients are algebraic meromorphic sections
of the appropriate line bundles, so their local-system de Rham classes are
the same rational classes used in Section 4. A source neighbourhood is
shrunk once so that all the finitely many chosen generic-member
transversality conditions hold along the fibre.

\section{Generic generators retain the original ideal}

Fix an exceptional component \(E\) from cases 2 or 3, and write
\(\rho=\rho_E\). Choose an integer
\[
m\geq\max\{3,\text{number of chosen original generators}\},
\qquad m>\rho .
\]
Take \(m\) sufficiently general linear combinations \(g_a\) of the original
generators, with coefficient matrix of full column rank. They still generate
\(I\), rather than only a reduction or its integral closure.

Because \(I\mathcal O_Y\) is invertible and its divided linear system is base
point free, the members can simultaneously be chosen so that, near the
exceptional fibre:

\begin{itemize}
\item each \(g_a\) has valuation \(N_A\) along every original component \(A\);
\item its additional strict transform is smooth and transverse to the original
  divisor, misses its intersections, and has \(d_E\) distinct intersections
  with \(E\);
\item the additional intersections from different members are disjoint.

\end{itemize}
These are open Bertini conditions, imposed on the coefficient matrix
after retaining the full-rank condition. The original principalization
therefore also resolves the reduced support of \(\prod_a g_a\) near the fibre.

Choose positive rational numbers \(\alpha_a<1\) with
\(\sum_a\alpha_a=\rho\), for example \(\alpha_a=\rho/m\). Set
\[
u_\alpha=\prod_a g_a^{-\alpha_a},\qquad \omega=dx_1\wedge dx_2 .
\]
The normal exponent of \(\pi^*(u_\alpha\omega)\) at \(E\) is \(-1\), since
\(N_E\sum_a\alpha_a=\nu_E\). Its Poincaré residue is a rank-one-local-system
valued one-form
\[
\Omega_E=\operatorname{Res}_E\pi^*(u_\alpha\omega) .
\]
It is nonzero everywhere on \(E^\circ\). At an original puncture its local
form is \(z^{\epsilon_A-1}U(z)\,dz\), with \(U(0)\ne0\). At a new puncture
from \(g_a\), its local form is \(z^{-\alpha_a}U(z)\,dz\). Hence every
puncture has exponent \(\epsilon-1\) with \(\epsilon<1\).
The number of punctures is
\begin{equation*}
k_E+m d_E\geq3. \tag{4}
\end{equation*}

\section{A vector field with too many zeros}

Here is the nonvanishing statement needed for (4).

\begin{lemma}\label{zeros} Let \(C=\mathbb P^1\), let \(P\) be a set of at least three
points, and let \(\mathscr L\) be a rank-one regular-singular local system
of finite monodromy on \(C\setminus P\). Suppose an \(\mathscr L\)-valued
one-form \(\Omega\) has no zeros on \(C\setminus P\) and has local form
\(z^{\epsilon_p-1}U_p(z)\,dz\), where \(U_p(0)\ne0\) and
\(\epsilon_p<1\) is rational at every \(p\in P\). Then
\[
                         [\Omega]\ne0\quad\text{in }H^1_{\rm dR}
                         (C\setminus P,\mathscr L).
\]

\end{lemma}
\begin{proof} If the class vanished, algebraic regular-singular de Rham
comparison on the punctured projective curve would give a primitive
\(\Phi\), meromorphic in the regular-singular coefficient bundle, with
\(\nabla\Phi=\Omega\). Equivalently, one can pass to a finite cover
trivializing the finite monodromy and use the corresponding eigenspace.
The quotient
\[
                              v=\Phi/\Omega
\]
is a single-valued meromorphic vector field on \(C\).

In a coordinate \(z\), write \(v=a(z)\partial_z\). The primitive equation is
\begin{equation*}
a'(z)+a(z)\left((\epsilon_p-1)/z+U_p'(z)/U_p(z)\right)=1. \tag{5}
\end{equation*}
If \(a\) had a pole or a nonzero constant term at \(p\), its first term
\(a_mz^m\), with \(m\leq0\), would give the nonzero coefficient
\((m+\epsilon_p-1)a_mz^{m-1}\) on the left. This is impossible because
\(m+\epsilon_p-1<0\). Thus \(v\) is regular and vanishes at every puncture.
Away from the punctures \(\Omega\) has no zeros, so \(v\) has no poles.
It is therefore a holomorphic section of \(T_{\mathbb P^1}\simeq\mathcal
O_{\mathbb P^1}(2)\) vanishing at at least three distinct points. It must
be zero, contradicting (5).

When \(\epsilon_p=0\), the leading logarithmic residue already prevents
exactness locally: (5) also shows that an order-one zero of \(a\) cannot
produce its constant right-hand side. Thus the resonant zero-residue-number
case is included without dividing by \(\epsilon_p\). \end{proof}

Applying the lemma to \(\Omega_E\) proves its nonvanishing. Twisted de Rham duality gives a twisted one-cycle
\(\gamma\) with \(\int_\gamma\Omega_E\ne0\).

\section{From the graph quotient to a residue}

\label{map}Let \(s=(s_1,\ldots,s_m)\), let \(S=\sum_a s_a\), and write
\(s_a^{\underline{\nu_a}}=s_a(s_a-1)\cdots(s_a-\nu_a+1)\).
On the entire graph module define the multivariate Mellin symbol
\begin{equation*}
\begin{split}
\mathfrak M:B_g&\longrightarrow
\mathcal O_X[(\prod g_a)^{-1},s]\,g^s,\\
\mathfrak M(h u^\nu\delta)&=
(-1)^{|\nu|}\left(\prod_a s_a^{\underline{\nu_a}}\right)
h\,g^{-\nu}g^s.                                                  
\end{split} \tag{6}
\end{equation*}
The localized ring is the receiving rank-one connection. Neither (2) nor
the source ideal is localized or replaced.

The falling-factorial recursion proves, for every \(\nu\),
\begin{equation*}
\mathfrak M(\partial_{x_j}w)=\partial_{x_j}\mathfrak M(w),\qquad
\mathfrak M(s_Iw)=S\,\mathfrak M(w). \tag{7}
\end{equation*}
For the second identity,
\[
s_I(h u^\nu\delta)=|\nu|h u^\nu\delta-
\sum_a g_a h u^{\nu+e_a}\delta,
\]
and the coefficient after (6) is
\(|\nu|+\sum_a(s_a-\nu_a)=S\).
The first identity is the product rule for \(h g^{-\nu}g^s\).
Thus (6) is a \(\mathcal D_X[S]\)-linear source map.

Evaluate \(s_a=-\alpha_a\). Normal monodromy around \(E\) is trivial, so
the residue map on the meromorphic twisted de Rham complex is defined.
For an element \(w\in N\), let
\begin{equation*}
\Lambda_E(w)=
\left[\operatorname{Res}_E\pi^*
  \bigl(\mathfrak M(w)|_{s=-\alpha}\,\omega\bigr)\right]
\in H^1_{\rm dR}(E^\circ,\mathscr L_{E,\alpha}). \tag{8}
\end{equation*}
For elements with higher normal poles, (8) means the canonical cohomological
residue, equivalently the normal-tube period. This avoids making a
coordinate-dependent choice of a Laurent coefficient.

We now prove that (8) kills the whole \(N^+\). A spanning seed of
\(I\mathcal A_I\delta\) is
\[
h g^\beta u^\nu\delta,\qquad |\beta|=|\nu|+1 .
\]
Its evaluated symbol is a scalar times
\begin{equation*}
h\,g^{\beta-\nu}u_\alpha,\qquad
\operatorname{ord}_E(g^{\beta-\nu})=
N_E(|\beta|-|\nu|)=N_E. \tag{9}
\end{equation*}
The exponents \(\beta_a-\nu_a\) can be negative. They are retained. All
their possible angular poles lie among the removed punctures.

For any \(P\in\mathcal D_X\), the Green identity gives
\begin{equation*}
P(hg^{\beta-\nu}u_\alpha)\,\omega
 =hg^{\beta-\nu}u_\alpha\,P^\dagger\omega+\nabla\eta_P . \tag{10}
\end{equation*}
The transpose \(P^\dagger\omega\) is a holomorphic source top form, because
the coefficients of \(P\) are holomorphic. Its pullback cannot reduce the
normal order of \(\pi^*\omega\). Therefore the first term in (10), after
pullback, has normal order at least \(N_E-1\geq0\) and zero residue along
\(E\). The second term has exact cohomological residue. It has only finite
meromorphic poles on the chosen complement, so the Green and residue maps
are defined on the same de Rham complex. Consequently
\begin{equation*}
\Lambda_E(N^+)=0,\qquad
                  \Lambda_E(\delta)=[\Omega_E]\ne0. \tag{11}
\end{equation*}
By (7), this yields the marked \(\mathbb C[S]\)-linear map
\begin{equation*}
Q_I\longrightarrow
H^1_{\rm dR}(E^\circ,\mathscr L_{E,\alpha}),\qquad
S\mapsto-\rho, \qquad [\delta]\mapsto[\Omega_E]\ne0. \tag{12}
\end{equation*}
In particular \(b_I(-\rho)=0\).

Equivalently, the BMS functional equation consists of shifts
\(g^{s+c}\) with \(\sum_a c_a=1\). Every such term gains exactly \(N_E\)
on \(E\), which is the same calculation as (9). Formula (12) proves that
the comparison selects the original unit quotient.

The Green identity and the tube interpretation follow the approach of Tan \cite[Sections 3--4]{Tan}. The valuation gain in (9) is what makes the argument apply to all total-one shifts of the ideal.

\section{Common curve components}

If the pole comes from a common strict-transform component \(A\) of
multiplicity \(N_A\), a smooth point of its image sufficiently close to
\(x\) has \(I=(z^{N_A})\) up to an invertible factor. Its Bernstein--Sato
polynomial is
\[
                         \prod_{j=1}^{N_A}(s+j/N_A).
\]
The local functional equation at \(x\) restricts to such points, so
\(s+1/N_A\) divides \(b_{I,x}\). One can also use (8) with the nonzero
normal residue on that smooth component; the same total-one calculation
kills \(N^+\).

Sections 3--6 and the complete surface pole list prove the root assertion
for every topological pole.

\section{Full multiplicity}

\label{tree}We record why every possible double pole is already in the exact
log-canonical block.

The dual graph of the exceptional divisor, together with the common strict
branches as leaves, is a tree. Give its vertex \(A\) the value
\(\rho_A=\nu_A/N_A\). At an exceptional vertex \(E\), a neighbour is weakly
lower precisely when \(\epsilon_A\leq0\).

Suppose two distinct neighbours are weakly lower. Formula (3) and
\(\epsilon_A<1\) show that this can occur only when \(k_E=2\),
\(d_E=0\), and both neighbours have exactly the same ratio as \(E\).
Indeed, if \(k_E>2\), the sum is strictly less than \(k_E-2\); if
\(k_E=2\), any strict decrease makes the sum negative. Both contradict
(3). In particular, a flat edge cannot be adjacent to any strict decrease,
and a strict local maximum is impossible.

It follows that every flat edge has the global minimum value
\[
                     c=\min_A\nu_A/N_A=\operatorname{lct}_x(I).
\]
For completeness, if a lower vertex existed, take the unique path from
the flat edge to it. A maximum along that path either produces a vertex
with two decreasing directions, or a flat chain with a decreasing exit.
Each contradicts the preceding local property. Strict components are
leaves and cannot be an internal maximum on this path.

This ordered-tree property is already recorded by Van Proeyen and Veys \cite[Proposition 3.3]{VVP}. Their Section 4 explicitly observes
that only the largest candidate pole can have order two. 

On a surface, a pole of order two in the resolution expression can only
come from an intersection of two components with the same ratio.
Every such intersection is therefore \(c\)-critical. If \(\pi\) is the
identity and the original divisor already has normal crossings, the same
conclusion follows directly from its at most two components.

\subsection*{The order at the first pole}\label{double}
We give the local multiplicity argument to keep the double-pole step independent of any other ideal case. For a nonzero ideal on a smooth germ, the multiplicity of $-c$ in $b_I$ is the largest number $r$ of components of ratio $c$ meeting over the point. This is a consequence of scalarization \cite[Theorem 1.1]{M} and the Archimedean pole theorem \cite[Theorem 1.1 and the subsequent positivity assertion]{DLY}.

Indeed, take $t$ generators $f_i$ and put $R=\sum |f_i|^2$, $F=\sum y_if_i$. Choose nonnegative smooth cutoffs $\phi$ on the source and $\psi(y)=\chi(\|y\|^2)$ on $\mathbb C^t$, both compactly supported in small neighbourhoods, positive near the marked points and with $\chi$ constant near zero. Unitary invariance and polar integration give
\[
\frac{\int |F|^{2s}\phi\psi}{\Gamma(s+1)}
 = A_\chi(s)\int R^s\phi,\qquad
 A_\chi(s)=\frac{\pi^t}{\Gamma(s+t)}
 \int_0^\infty v^{s+t-1}\chi(v)\,dv .
\]
Here we use Lebesgue measure in the multiplier variables. The spherical average of $|\omega_1|^{2s}$ is $\Gamma(t)\Gamma(s+1)/\Gamma(s+t)$. Since $c\le\operatorname{codim}_x V(I)\le t$, the factor $A_\chi$ is regular and positive at $-c$. At $c=t$ the simple pole of the integral has residue $\chi(0)$ and cancels that of the gamma function.

At $(x,0)$ the scalarization identity gives $b_F(s)=(s+1)b_{I,x}(s)$. In the local comparison one takes the multiplier-weight $-1$ part of a Bernstein operator, whose coefficients are then polynomial in the multipliers, and uses the coefficient comparison of \cite{M}. The minimal exponent of $F$ is $c$. The reduced Archimedean distribution on the left has pole order equal to the multiplicity of $-c$ in the reduced polynomial, by \cite{DLY}. Positivity detects it with the chosen cutoffs. On the right each critical normal variable has radial integral proportional to $(s+c)^{-1}$. The others are integrable there. A nonnegative partition on the resolution gives a positive leading coefficient at an intersection attaining $r$, without cancellation. This proves the stated equality.

In particular any double pole gives
\begin{equation*}
(s+c)^2\mid b_{I,x}(s). \tag{13}
\end{equation*}
All other poles are simple and were proved in Section 5 or 6. This proves
(1), including multiplicities.

\section{Related zeta functions and arithmetic poles}

\label{arith}The proof of the Bernstein factor is complex analytic and depends only on
the original ideal germ and its principalization. It gives the factor
for every divisor in the surface pole list, independently of whether that
divisor survives cancellation for a particular zeta realization.

Van Proeyen and Veys \cite[Remark 4.5]{VV} give the same necessary divisor list for
the motivic and Hodge zeta functions and for the arithmetic zeta functions
in their conventions. Whenever the resolution formula is available with
these cancellations, the root conclusion follows immediately. Its maximal
number of equal-ratio denominators is at most two, and an order-two pole
has real part \(-c\); (13) gives the required multiplicity.

In particular, let an algebraic surface ideal and its minimal
principalization admit a compatible split model over a discrete valuation
ring with good reduction. For the standard local arithmetic integral and
every finite extension preserving this compatibility, a pole
\(s_0\) of order \(r\) satisfies
\[
                    (s-\operatorname{Re}s_0)^r\mid b_I(s).
\]
For a number-field ideal this applies at all places where the resolution spreads out with compatible split good reduction. Over a field of definition of the split data, spreading out excludes only finitely many places.
No assertion about a broader arithmetic model is inferred merely from
the displayed topological formula; the broader scope is determined by the
arithmetic cancellation theorem being used.

For clarity, the split good-reduction assertion includes poles with
nonzero imaginary part. Here is the cancellation check retaining their
phases. Put $Q$ equal to the residue cardinality, let
\(L_A(s)=\nu_A+N_As\), and let \(X_A=Q^{L_A(s)}\). For a non-Rees
exceptional component with \(E^2=-b\) and valency $k$ at most two,
intersection and adjunction give
\[
 \sum_{A\cap E\ne\varnothing}N_A=bN_E,
 \qquad
 \sum_{A\cap E\ne\varnothing}\nu_A=b\nu_E+k-2 .
\]
For $k=1$ the coefficient of the $E$-denominator, after grouping its open
stratum and its intersection stratum, is proportional to
\[
 Q+\frac{Q-1}{X_A-1},\qquad X_A=Q^{-1}X_E^b .
\]
It vanishes whenever \(X_E=1\). For $k=2$ the corresponding coefficient is
\[
 (Q-1)+\frac{Q-1}{X_A-1}+\frac{Q-1}{X_B-1},
 \qquad X_AX_B=X_E^b .
\]
It also vanishes at \(X_E=1\) whenever the other two denominators are
nonzero. If another denominator is zero there, equality of the absolute
values forces equal real ratios. Such an edge has the minimum ratio by
Section 7 and is already covered with multiplicity by the first-pole calculation. Thus these
cancellations hold for every root-of-unity phase in the arithmetic
resolution formula. They leave precisely the same necessary divisor list
for all real parts of poles on the stated split good-reduction models.

\section{Embedding dimension at most two}\label{ambient}
\begin{corollary}
Let $Z$ be a nonempty proper closed subscheme germ of a smooth complex $n$-dimensional space $X$. If the embedding dimension of $\mathcal O_{Z,x}$ is at most two, then its defining ideal satisfies the conclusion of Theorem~\ref{main}. The ambient dimension is arbitrary.
\end{corollary}
\begin{proof}
First let $I$ be a nonzero proper ideal on a smooth space $X$, and put
\[
 J=(I,z_1,\ldots,z_e)\subset\mathcal O_{X\times\mathbb C^e},\qquad e\ge1.
\]
The additive Thom--Sebastiani theorem \cite[Theorem 5]{BMS} gives
\begin{equation*}
                         b_J(s)=b_I(s+e). \tag{14}
\end{equation*}
Indeed, the coordinate ideal has polynomial $s+e$ with root multiplicity one. The maximum formula in that theorem translates every root by $-e$ and preserves its multiplicity.

Use the maximum norm for the generators and write $T=Q^{-s}$. In normalized arithmetic integration over a product domain in $X$ and the full integral $z$ lattice, the independent coordinate tail is $Q^{-ek}$. Consequently
\begin{equation*}
 Z_J(s)=\frac{1-Q^{-e}}{1-Q^{-s-e}}
       +\frac{Q^{-e}(1-Q^{-s})}{1-Q^{-s-e}}Z_I(s+e). \tag{15}
\end{equation*}
In the variable $T$, this follows from the tail generating functions
$H_I(T)=(TZ_I(T)-1)/(T-1)$ and $H_J(T)=H_I(Q^{-e}T)$.
When $Q^{-s-e}=1$, the identity $Z_I(s+e)=Z_I(0)=1$ cancels the apparent pole. At a shifted pole of real part $-\rho-e$, with $\rho>0$, the coefficient of $Z_I(s+e)$ is regular and nonzero, so the pole order is unchanged at every phase.

For a smaller product lattice the tails agree with a nonzero constant times $Q^{-ek}$ times the old tails for all sufficiently large $k$. The finite discrepancy gives a polynomial in $T$ and leaves the shifted poles and their orders unchanged. This gives the arithmetic germ assertion in compatible coordinate charts.

The identical arc-tail identity gives the non-equivariant motivic and Hodge versions. The topological specialization is
\begin{equation*}
 Z_{\mathrm{top},J}(s)=\frac{e+sZ_{\mathrm{top},I}(s+e)}{s+e}. \tag{16}
\end{equation*}
The apparent pole at $s=-e$ is removable since $Z_{\mathrm{top},I}(0)=1$. At $s=-\rho-e$ the coefficient is $(\rho+e)/\rho\ne0$. Thus each pole shifts with its order. Independent smooth cylinder coordinates preserve the polynomial and the normalized zeta function.

Now let $d$ be the embedding dimension of $Z$. Choose $n-d$ elements of its ideal with independent linear parts. The analytic inverse function theorem puts them among the source coordinates. Writing them as $z_1,\ldots,z_{n-d}$, the complete ideal becomes
\[
 (z_1,\ldots,z_{n-d},I(x_1,\ldots,x_d)).
\]
If $d=2$ and $I$ is nonzero, apply Theorem~\ref{main} and the translation above. For $d=1$ a nonzero proper $I$ is generated by a power of its coordinate. Its polynomial and zeta denominator give the assertion directly. If $I$ is zero, the ideal is a smooth coordinate ideal, with polynomial $s+n-d$ and the corresponding simple pole. This includes the smooth point when $d=0$.

The argument allows nilpotent structure on $Z$. In the arithmetic case we retain the compatible split good-reduction hypotheses of Section~8 and compatible local coordinate charts, also over finite extensions preserving those conditions.
\end{proof}

\section{Independent sums and exact pole orders}\label{sums}

Write $Z_I$ for the local topological zeta function in this section.
There is a unique exponential polynomial $F_I$ on $t\ge0$ with
\[
 \int_0^\infty e^{-st}F_I(t)\,dt=\frac{1-Z_I(s)}s .
\]
Indeed $Z_I(0)=1$ and $Z_I$ is proper with strictly negative poles.
In partial fractions a term $a/(s+\rho)^j$ on the right corresponds to
$a t^{j-1}e^{-\rho t}/(j-1)!$. Thus a pole of order $r$ at $-\rho$
corresponds to a nonzero polynomial of degree $r-1$ multiplying
$e^{-\rho t}$.

\begin{theorem}
For nonzero proper ideal germs $I_i$ on independent smooth complex
germs, let $J=\sum_{i=1}^h I_i$ on the product germ. Then
\[
                        F_J(t)=\prod_{i=1}^h F_{I_i}(t).
\]
Collect equal exponents on the right. Each surviving term
$P(t)e^{-\rho t}$ gives a pole at $-\rho$ of order exactly
$1+\deg P$, and these are all the poles. In particular, the
pole-order implication (1) is preserved by such sums.
\end{theorem}
\begin{proof}
On a principalization of one block, associate to each stratum over
the marked point, indexed by $A$, the signed measure
\[
 \chi(E_A^\circ\cap\pi^{-1}(x))
        \exp\!\left(-\sum_{a\in A}\nu_a u_a\right)
        \prod_{a\in A}du_a,\qquad u_a\ge0 .
\]
Push it to the half-line by $v=\sum N_a u_a$ and sum over strata.
The Laplace transform is the resolution formula for $Z_I$. Its
mass is one, as is also seen by setting $s=0$ successively in
the blowup formula. The tail above $t$ has Laplace transform
$(1-Z_I(s))/s$ by integrating first from $0$ to $v$.
These measures have no atoms, since a component of positive order
is present over the point.

On the product of the resolutions the sum ideal is locally generated
by one monomial from each block. Subdivide the product orthants
regularly so that $\min_i v_i$ is linear on each cone.
Such a subdivision principalizes the monomial ideal. One may take
a common regular refinement of its Newton fan on the boundary
complex, refining faces compatibly. For a primitive ray $w$ its ideal
order is $\min_i v_i(w)$ and its log discrepancy is $\nu(w)$, the
sum of the original linear forms evaluated on the blocks. The latter
identity follows by pulling back logarithmic differentials.
Over the open product stratum, cones of smaller dimension mapping
to its interior have fibres with a positive-dimensional torus factor
and Euler characteristic zero. Each full-dimensional cone has lattice
Jacobian one in its regular ray coordinates. Its denominator product
is therefore the integral of
$\exp(-\nu(u)-s\min_i v_i(u))$ over that cone.
These computations are local on the product strata and add by
Euler characteristic. Summing the cones gives exactly the pushforward
of the product signed measure by the minimum. Its tail is the
product of the tails, proving the identity.

Let $m_i(\alpha)$ denote the multiplicity of $-\alpha$ in $b_{I_i}$.
If (1) holds in each block, the degree of a product term plus one
is bounded by
\[
 \max_{\substack{\sum_i\alpha_i=\rho\\ m_i(\alpha_i)>0}}
            \left(\sum_i m_i(\alpha_i)-h+1\right).
\]
Collecting terms cannot raise this bound. It is exactly the
multiplicity of $-\rho$ in $b_J$ by \cite[Theorem 5]{BMS}
applied to the exterior product at the marked points.
\end{proof}

For example an independent block $(z^a)$ has tail $e^{-t/a}$.
Adjoining any number of independent pure powers therefore translates
every topological pole by $-\sum_i1/a_i$, preserving its order.
This includes (16). In contrast, for disjoint-variable \emph{products}
the zeta functions multiply directly. For the corresponding product
theorem for Bernstein polynomials of polynomial ideals see Xu and
Zuo \cite[Theorem 1.4]{XZ}.

\begin{corollary}
Arbitrary independent sums of the ideals in Section~\ref{ambient}
satisfy (1), without a bound on the total embedding dimension.
The arithmetic conclusion holds on the corresponding compatible
product domains at every phase.
\end{corollary}
\begin{proof}
The topological statement follows from the theorem. For the
arithmetic assertion use $T=Q^{-s}$ and the normalized discrete
tails in (15). In each block $(TZ_i(T)-1)/(T-1)$ has precisely
the finite poles of $Z_i$ with their orders, since $Z_i(1)=1$.
Partial fractions give the tail for all large $k$ as a finite sum
of $P_\lambda(k)\lambda^k$ with
$\deg P_\lambda+1$ equal to the order at $T=\lambda^{-1}$.
The real slope is $-\log_Q|\lambda|$.
The tail of the sum is the product of the tails. Multiplication
adds the slopes and the degrees, even for nonreal $\lambda$.
After grouping equal bases the same maximum formula proves the
assertion. Finitely many initial coefficients change no poles.
\end{proof}

\section*{A question}
\begin{question}
For an ideal on a smooth complex threefold, does every pole of order $r$ of its local topological zeta function give a factor $(s+\rho)^r$ at the corresponding value $-\rho$?
\end{question}
The exceptional strata can now be surfaces. The degree of a tangent bundle on a punctured rational curve no longer rules out a twisted primitive, and an equal-ratio crossing need not be at the first pole.

\end{document}